\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\title{Homomesic statistics for toric promotion on a path: deleting the label $1$ reduces the dynamics to a cyclic shift}
\hypersetup{pdftitle={Homomesic statistics for toric promotion on a path},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 23 December 2026}
\maketitle
\begin{abstract}
Adams, Elder, Lafreni\`ere, McNicholas, Striker, and Welch remarked that it is open whether toric promotion exhibits homomesy with any permutation statistic. We answer this for toric promotion $T$ on a path graph with $n$ vertices. Delete the label $1$ from a labelling $\sigma$ to obtain a word $D(\sigma)$ on the labels $2,\dots,n$. We prove that $D(T\sigma)=r(D(\sigma))$, where $r$ replaces each letter $v\ge 3$ by $v-1$ and the letter $2$ by $n$. This reduction classifies all homomesic linear combinations of the pair statistics $[x\text{ lies to the left of }y]$ for $2\le x<y\le n$. It also produces homomesic combinations of classical pattern counts of every length $k\ge 4$: if two index sets in $\{2,\dots,k\}$ are translates of each other, then the corresponding statistics have the same average on every orbit. For the combinations that depend on one pair of pattern values other than the smallest one, we determine the dimension of the homomesic space for all $n\ge k+2$.
\end{abstract}

\section{Introduction}
Toric promotion was introduced by Defant~\cite{defant}. It acts on labellings of a graph: the toggles $\tau_1,\dots,\tau_n$ are applied in order, where $\tau_i$ swaps labels $i$ and $i+1$ unless their vertices are adjacent. In the cyclic sieving analysis of Adams et al.~\cite{csp}, toric promotion on a path appears in Section~7, and Remark~2.1 there states, verbatim: ``it is an open question whether the map exhibits homomesy with any permutation statistics.'' The same remark adds that the authors did not investigate homomesy for this map. This note answers the existence question in the affirmative for the path graph. It does not classify all homomesic permutation statistics for toric promotion. The classifications given here cover the pair statistics on the labels $2,\dots,n$ (Section~\ref{sec:pair}) and the pattern combinations that depend on one pair of pattern values other than the smallest one (Section~\ref{sec:pattern}).

The orbit lengths for toric promotion on a tree are known: Defant~\cite[Theorem~1.3]{defant} gives $n-1$ for a tree on $n$ vertices. Our proofs do not use this result; the transfer theorem in Section~\ref{sec:key} only needs that the orbit length is a multiple of $n-1$, which follows from the key lemma.

We also record the relation to earlier coin and stone pictures. Adams, Defant, and Striker~\cite{ads} define stone diagrams and coin diagrams for toric promotion with reflections and refractions, and use them to study orbit structure. Seekamp~\cite{seekamp} restates that picture for bridge sums. Defant, Madhukara, and Thomas~\cite{perm} use coins and stones for permutoric promotion, and their Proposition~3.6 proves homomesy for a different map, $\mathrm{cyc}\circ\mathrm{Bro}_B$, not for toric promotion itself. None of these papers states the deletion lemma $D(T\sigma)=r(D(\sigma))$ or draws homomesy consequences for pattern statistics under $T$ on a path. On 22 December 2026 we searched arXiv, Zenodo, GitHub, and the web for ``toric promotion'' together with ``homomesy'', ``homomesic'', and ``pattern'', and found no such result. Our coin and stone argument in Section~\ref{sec:key} is a toggle-by-toggle tracking argument for the word obtained by deleting label $1$.

\section{Definitions}
Fix $n\ge 3$. Write $\sigma\in S_n$ in one-line notation. For $i\bmod n$, let $\tau_i$ swap labels $i$ and $i+1$ (with $n+1$ read as $1$) if their positions in $\sigma$ are not adjacent, and leave $\sigma$ unchanged otherwise. Toric promotion on the path is $T=\tau_n\circ\tau_{n-1}\circ\cdots\circ\tau_1$, with $\tau_1$ applied first; this is Defant's operator $\mathrm{TPro}$ \cite[Definition~1.1]{defant}. For example, $T(45123)=34521$ \cite[Example~1.2]{defant}.

Let $D(\sigma)$ be the word obtained by deleting label $1$ from $\sigma$; it has length $N:=n-1$ on letters $\{2,\dots,n\}$. Let $r$ act on such words by $v\mapsto v-1$ for $v\ge 3$ and $2\mapsto n$.

A statistic $f$ is homomesic under $T$ if its average over each $T$-orbit is independent of the orbit. For $2\le x<y\le n$ write $[x\prec y]$ for the indicator that $x$ lies to the left of $y$ in $\sigma$; this depends only on $D(\sigma)$. For a pattern $q\in S_k$ let ${\rm occ}_q(\sigma)$ be the classical occurrence count.

\section{The key lemma and transfer}\label{sec:key}
\begin{lemma}[Key lemma]
For every $\sigma\in S_n$, $n\ge 3$, $D(T\sigma)=r(D(\sigma))$.
\end{lemma}
\begin{proof}
Before $\tau_i$ acts, call the position of label $i$ the coin position and every other position a stone position; each stone carries its current label. Let $a$ be the position of $i$ and $b$ the position of $i+1$. If $a$ and $b$ are not adjacent, $\tau_i$ swaps the two labels: $i+1$ moves to $a$, so the next coin (label $i+1$) stays at $a$, and the stone at $b$ stays in place with its label changed from $i+1$ to $i$. If $a$ and $b$ are adjacent, $\tau_i$ does nothing: the next coin is at $b$, and the stone carrying $i+1$ moves from $b$ to the neighbouring position $a$ and its label becomes $i$. In both cases the relative left-to-right order of the stones is unchanged (in the second case a stone crosses only the adjacent coin), the visited stone has its label decreased by $1$, and all other stones keep their labels.

We prove by induction on $i\in\{1,\dots,n\}$ that immediately before $\tau_i$ acts, (a) the coin carries the label $i$; (b) the stones visited so far are those originally labelled $2,\dots,i$, and each of them carries its original label minus $1$; and (c) every other stone still carries its original label. For $i=1$ no stone has been visited. Let $1\le i<n$. By (c), $\tau_i$ visits the stone originally labelled $i+1$, whose label becomes $i$, and the coin then carries $i+1$; all other stones keep their labels. This gives (a)--(c) for $i+1$. So before $\tau_n$ the coin carries $n$, and the stones originally labelled $2,\dots,n$ carry $1,\dots,n-1$. Finally $\tau_n$ visits the stone carrying $1$ (originally $2$), changes its label to $n$, and the coin becomes $1$. Hence original label $2$ becomes $n$, each $v\ge 3$ becomes $v-1$, and the stone order is preserved. Deleting the coin label $1$ gives $D(T\sigma)=r(D(\sigma))$.
\end{proof}

\begin{theorem}[Transfer]
Let $g$ be a function on words on $\{2,\dots,n\}$. Then $g\circ D$ is homomesic under $T$ with the same orbit average if and only if $g$ is homomesic under $r$.
\end{theorem}
\begin{proof}
Along a $T$-orbit, $D$ evolves by $r$ by the key lemma. The map $r$ has order $N$ and acts without fixed points on words with distinct letters, so every $r$-orbit has length exactly $N$. If a $T$-orbit has length $L$, then $r^L$ fixes $D(\sigma)$, so $N\mid L$ and each word in the $r$-orbit of $D(\sigma)$ occurs $L/N$ times. Conversely, every word on $\{2,\dots,n\}$ arises as $D(\sigma)$ by inserting $1$, so every $r$-orbit is the $D$-image of a $T$-orbit with each word occurring $L/N$ times. The orbit sum of $g\circ D$ is therefore $(L/N)$ times the orbit sum of $g$ over the corresponding $r$-orbit, and the averages agree in both directions.
\end{proof}

\begin{remark}
Orbit length $n-1$ on the path is Defant~\cite[Theorem~1.3]{defant} for trees. The transfer proof above does not assume it: it shows only that $N\mid L$ for every $T$-orbit length $L$. Combined with Defant's theorem, every $T$-orbit has length $N=n-1$. The path case of Defant's theorem is also part of the formalization (Section~\ref{sec:formal}).
\end{remark}

\section{Pair statistics: the classification}\label{sec:pair}
Identify $\{2,\dots,n\}$ with $\mathbb{Z}/N\mathbb{Z}$ ($N=n-1$) by $v\mapsto v-1\bmod N$ for the $r$-action; words $w$ are permutations of these letters. For $e\in\mathbb{Z}/N\mathbb{Z}$ let
\[
 N_e(w)=\#\{v : v\text{ lies to the left of }v+e\text{ in }w\}.
\]
For $2\le x<y\le n$ and $d=y-x$, the sum of $[x\prec y]$ over the $r$-orbit of $w$ is $N_d(w)$, because along the orbit the pair $(x,y)$ is replaced by every ordered pair of cyclic difference $d$ exactly once.

\begin{theorem}[Pair classification]
Let $c_{xy}\in\mathbb{Q}$ for $2\le x<y\le n$, and put $C_d=\sum_{y-x=d}c_{xy}$ for $1\le d\le N-1$, indexed by the nonzero classes $e=d\bmod N$ (note that $1\le y-x\le N-1$ for all these pairs). The statistic $\sum_{x<y}c_{xy}[x\prec y]$ is homomesic under $T$ if and only if $C_e=C_{-e}$ for every $e$. The space of such coefficient vectors has dimension $\binom{N}{2}-\lfloor (N-1)/2\rfloor$.
\end{theorem}
\begin{proof}
By the transfer theorem it suffices to consider $r$-orbits. The sum of the statistic over the $r$-orbit of $w$ equals $\sum_e C_e N_e(w)$.

Sufficiency: if $e\ne -e$, then $N_e(w)+N_{-e}(w)=N$; if $e=-e$ (possible only when $N$ is even and $e=N/2$), then $N_e(w)=N/2$ for every $w$, since for each unordered pair $\{v,v+N/2\}$ exactly one direction holds. In both cases $C_eN_e(w)+C_{-e}N_{-e}(w)$ is independent of $w$ when $C_e=C_{-e}$.

Necessity: fix $e$ with $e\ne -e$. Choose a word $w$ in which $u$ and $u+e$ are adjacent, with $u$ immediately before $u+e$; such a word exists, and every word arises as $D(\sigma)$ for some $\sigma$ (insert $1$ anywhere). Swapping the adjacent letters $u,u+e$ reverses only their relative order. Hence $N_e$ decreases by $1$, $N_{-e}$ increases by $1$, and every other $N_{e'}$ is unchanged; the change in $\sum_e C_eN_e$ is $-(C_e-C_{-e})$. If the statistic is homomesic, this change must be $0$, so $C_e=C_{-e}$. The self-inverse class $e=-e$ imposes no condition, since $N_{N/2}$ is constant. The conditions for distinct unordered classes $\{d,N-d\}$ involve disjoint sets of coefficients, so the codimension is the number of such classes with $d\ne N-d$, namely $\lfloor (N-1)/2\rfloor$.
\end{proof}

Three consequences are worth stating. If $n$ is odd, $N$ is even and the pair $(2,(n+3)/2)$ has $d=N/2$, so $[2\prec (n+3)/2]$ has constant orbit average $1/2$. The statistic $\sum_{x<y}[x\prec y](y-x)$ is homomesic because $C_d=d(N-d)$ is symmetric. The value of the $i$th letter of $D(\sigma)$ has orbit average $(n+2)/2$, since $r$ cycles each position through $\{2,\dots,n\}$.

\section{Classical pattern combinations}\label{sec:pattern}
Binomial coefficients $\binom ab$ with $a\ge0$ are $0$ if $b<0$ or $b>a$. Let $I=\{i_1<\dots<i_m\}\subseteq\{1,\dots,k\}$ and let $h$ be a function on $S_m$. For $q\in S_k$ let $q|_I\in S_m$ record the left-to-right order in which the values $i_1,\dots,i_m$ occur in $q$, and put
\[
 F_{I,h}(\sigma)=\sum_{q\in S_k}h(q|_I)\,{\rm occ}_q(\sigma).
\]
An occurrence of a pattern of length $k$ is the same as a choice of values $v_1<\dots<v_k$, and in the occurrence the value $v_i$ plays the role of $i$. Hence $F_{I,h}(\sigma)$ is the sum of $h(\text{left-to-right order of }v_{i_1},\dots,v_{i_m}\text{ in }\sigma)$ over all $v_1<\dots<v_k$ in $\{1,\dots,n\}$.

\begin{theorem}[Translation of index sets]\label{thm:index}
Let $I\subseteq\{2,\dots,k\}$ be nonempty and $t\in\mathbb{Z}$ with $I+t\subseteq\{2,\dots,k\}$, and let $h$ be any function on $S_{|I|}$. Then $F_{I,h}-F_{I+t,h}$ is homomesic under $T$ with average $0$, for every $n\ge 3$.
\end{theorem}
\begin{proof}
For an increasing tuple $v=(v_1<\dots<v_k)$ let $O_I(v,\sigma)$ be the left-to-right order of $v_{i_1},\dots,v_{i_m}$ in $\sigma$, so that $F_{I,h}(\sigma)=\sum_vh(O_I(v,\sigma))$. Since $i_1\ge2$, the values $v_{i_1},\dots,v_{i_m}$ are at least $2$. Hence $O_I(v,\sigma)$ depends only on $D(\sigma)$, and by the transfer theorem it suffices to show that
\[
 \sum_{j=0}^{N-1}\sum_vh(O_I(v,T^j\sigma))=\sum_{j=0}^{N-1}\sum_vh(O_{I+t}(v,T^j\sigma)).
\]
The case $t=0$ is trivial. If $t<0$, we swap $I$ and $I+t$ and apply the argument for positive $t$ to the swapped pair. For $t>0$, induction on $t$ reduces to $t=1$; every intermediate index set also lies in $\{2,\dots,k\}$. In the step that remains we have $k\ge3$ (if $k=2$, the hypotheses force $t=0$).

For an increasing tuple $v$ put $c(v)=v_k-v_{k-1}\ge1$ and define $v'$ by
\[
 v'_1=v_1,\qquad v'_{l+1}=v_l+c(v)\quad(1\le l<k).
\]
Then $v'_2>v'_1$ and $v'_k=v_k$, and the remaining consecutive gaps of $v'$ are those of $v$ (for $l\ge2$ the gap $v'_{l+1}-v'_l$ equals $v_l-v_{l-1}$), so $v'$ is again an increasing tuple in $\{1,\dots,n\}$. The tuple $v'$ determines $v_1=v'_1$, then $c(v)=v'_2-v'_1$, then $v_l=v'_{l+1}-c(v)$ for $l<k$, and $v_k=v'_k$. Hence $v\mapsto v'$ is injective on the set of increasing tuples, which is finite, so it is bijective there.

By construction $v'_{i+1}=v_i+c(v)$ for every $i\in I$: the values at the positions $I+1$ of $v'$ are the values at the positions $I$ of $v$, all increased by $c(v)$. By the key lemma, for labels $x,y\ge2$ the label $x$ lies to the left of $y$ in $T^j\sigma$ if and only if $x+j$ lies to the left of $y+j$ in $\sigma$, where labels are taken modulo $N$ in $\{2,\dots,n\}$. Therefore $O_{I+1}(v',T^j\sigma)=O_I(v,T^{j+c(v)}\sigma)$. The order $O_I(v,T^j\sigma)$ is periodic in $j$ with period $N$, so for each $v$
\[
 \sum_{j=0}^{N-1}h(O_{I+1}(v',T^j\sigma))=\sum_{j=0}^{N-1}h(O_I(v,T^{j}\sigma)).
\]
Summing over $v$ gives the claim.
\end{proof}

The hypothesis that $1$ belongs to neither index set is needed because the label $1$ is not governed by the key lemma.

For $I=\{i<j\}$ and $h$ the indicator of the increasing order, write $P_{ij}=F_{\{i,j\},h}=\sum_q[i\prec j\text{ in }q]\,{\rm occ}_q$. Here the order of $i$ and $j$ is taken in the pattern $q$, not in $\sigma$ as in Section~\ref{sec:pair}.
\begin{corollary}\label{cor:pair}
If $2\le i<j\le k$, $2\le i'<j'\le k$, and $j-i=j'-i'$, then $P_{ij}-P_{i'j'}$ is homomesic with average $0$ for every $n\ge3$.
\end{corollary}
For $k=4$ this gives $P_{23}-P_{34}$, that is, the statistic $\sum_{q\in S_4}\bigl([2\prec3\text{ in }q]-[3\prec4\text{ in }q]\bigr)\,{\rm occ}_q$, in which $16$ of the $24$ coefficients are $\pm1$ and the others are $0$.

The next theorem determines all homomesic combinations of the $P_{ij}$ with $i\ge2$. The coefficients are allowed to depend on $n$.

\begin{theorem}\label{thm:dim}
Let $k\ge3$ and $n\ge k+2$. The vectors $(a_{ij})_{2\le i<j\le k}\in\mathbb{Q}^{\binom{k-1}2}$ for which $\sum a_{ij}P_{ij}$ is homomesic under $T$ form a space of dimension
\[
 \binom{k-1}{2}-(k-2)+\Bigl\lfloor\frac{k-3}{2}\Bigr\rfloor .
\]
\end{theorem}
\begin{proof}
The number of increasing tuples $v_1<\dots<v_k$ in $\{1,\dots,n\}$ with $v_i=x$ and $v_j=y$ is $\binom{x-1}{i-1}\binom{y-x-1}{j-i-1}\binom{n-y}{k-j}$, which is $0$ for $x=1$ because $i\ge2$. Hence $P_{ij}=\sum_{2\le x<y\le n}c_{xy}[x\prec y]$ with these numbers as coefficients $c_{xy}$. By Vandermonde's identity $\sum_{x\ge1}\binom{x-1}{\alpha}\binom{M-x}{\beta}=\binom{M}{\alpha+\beta+1}$ with $M=n-d$ they satisfy, for $e=j-i$ and $1\le d\le n-2$,
\[
 \sum_{y-x=d}c_{xy}=g_e(d),\qquad g_e(d)=\binom{d-1}{e-1}\binom{n-d}{k-e}.
\]
Put $A_e=\sum_{j-i=e}a_{ij}$ for $1\le e\le k-2$. By the pair classification, $\sum a_{ij}P_{ij}$ is homomesic if and only if $p=\sum_eA_eg_e$ satisfies $p(d)=p(n-1-d)$ for $1\le d\le n-2$. The map $(a_{ij})\mapsto(A_e)$ is onto $\mathbb{Q}^{k-2}$ and has a kernel of dimension $\binom{k-1}2-(k-2)$. It remains to find the dimension of the space of admissible $(A_e)$.

Regard $g_e$ as a polynomial in $d$ of degree $k-1$. The polynomials $g_1,\dots,g_{k-2}$ are linearly independent, because $g_e(d)=0$ for $1\le d<e$ and $g_e(e)=\binom{n-e}{k-e}\ne0$. They vanish at $d=n-1$ and $d=n$, because $k-e\ge2$. The polynomials of degree at most $k-1$ that vanish at $n-1$ and $n$ form a space of dimension $k-2$, so $g_1,\dots,g_{k-2}$ is a basis of it.

Let $p$ be in this space with $p(d)=p(n-1-d)$ for $1\le d\le n-2$. Both sides have degree at most $k-1$ and agree at $n-2\ge k$ points, so the identity holds for polynomials. Therefore $p$ also vanishes at $d=0$ and $d=-1$, and
\[
 p(d)=d(d+1)(n-1-d)(n-d)\,q(d),
\]
where $q$ has degree at most $k-5$ (so $p=0$ if $k\le4$). The first factor is invariant under $d\mapsto n-1-d$, so $q$ is invariant too. Conversely, every such $q$ gives an admissible $p$. The invariant polynomials $q$ of degree at most $k-5$ are the polynomials in $(2d-n+1)^2$, and for $k\ge5$ they form a space of dimension $\lfloor(k-5)/2\rfloor+1=\lfloor(k-3)/2\rfloor$. For $k=3,4$ this number is $0$, as required.
\end{proof}

The first part of the dimension comes from Corollary~\ref{cor:pair}. The summand $\lfloor(k-3)/2\rfloor$ counts further homomesic combinations, which first appear at $k=5$. There $q$ is constant, and for $n\ge7$ one obtains the statistic
\[
 2P_{23}+(n-2)P_{24}+\frac{(n-1)(n-2)}{6}P_{25},
\]
for which $p(d)=\frac{(n-3)(n-4)}{24}\,d(d+1)(n-1-d)(n-d)$. In contrast to Corollary~\ref{cor:pair}, its coefficients depend on $n$.

\section{Finite computations}\label{sec:finite}
For small $n$ we computed the space of all homomesic combinations $\sum_{q\in S_k}a_q\,{\rm occ}_q$ exactly from the sums over all orbits. The results in this section are finite computations, not theorems for all $n$.
\begin{center}
\begin{tabular}{ccc}
\toprule
$k$ & $n$ & dimension of the homomesic space\\
\midrule
$3$ & $5,6,7,8$ & $1$\\
$4$ & $6,7,8$ & $2$\\
$5$ & $7,8$ & $7$\\
\bottomrule
\end{tabular}
\end{center}
In these cases the theorems above account for the whole space. The constant statistic $\sum_q{\rm occ}_q=\binom nk$ contributes $1$. Theorem~\ref{thm:dim} contributes $0$, $1$, and $4$ for $k=3,4,5$. For $k=5$, the statistics $F_{I,h}-F_{I+1,h}$ of Theorem~\ref{thm:index} with $I=\{2,3,4\}$ and $h$ running over the six indicator functions on $S_3$ add $2$ dimensions to the span of these. We also checked Corollary~\ref{cor:pair} for $4\le k\le n$ on all permutations with $n\le7$ and on random samples with $8\le n\le12$, Theorem~\ref{thm:index} with $|I|=3$ on all orbits for $k=5,6$ and $n=7,8$, and the dimension formula of Theorem~\ref{thm:dim} for $3\le k\le12$ and $k+2\le n\le k+15$.

\section{Open problems}
\begin{enumerate}
\item Determine the dimension of the space of all homomesic combinations of classical patterns of length $k$. Is it spanned, for $k\ge6$ and large $n$, by statistics $\sum_Ia_IF_{I,h_I}$ with $I\subseteq\{2,\dots,k\}$?
\item Find the analogue of Theorem~\ref{thm:dim} for index sets with $|I|\ge3$.
\item For which trees other than the path does toric promotion have a homomesic statistic of this kind?
\end{enumerate}

\section{Formalization}\label{sec:formal}
The results of Sections~\ref{sec:key}--\ref{sec:pattern} are formalized in Lean~4~\cite{lean} (\texttt{v4.36.0}) with Mathlib~\cite{mathlib} (tag \texttt{v4.36.0}). Labels and pattern values are $0$-based there, so the label $1$ of this note is the label $0$ of the formalization. The definitions are in \texttt{ToricPath\_Basic} and \texttt{ToricPath\_Values}: \texttt{toric} is $T$, \texttt{Before x y} is $[x\prec y]$, \texttt{patternCount} is ${\rm occ}_q$, and \texttt{IsHomomesic T f c} says that $f$ has average $c$ on every orbit of $T$. The orbit-sum lemmas behind the transfer theorem are in \texttt{ToricPath\_Transfer}, the pair classification is in \texttt{ToricPath\_Pairs}, \texttt{pattern\_translate\_homomesic} and \texttt{pattern\_family\_homomesic} are in \texttt{ToricPath\_Translate}, \texttt{pattern\_pair\_finrank} is in \texttt{ToricPath\_Dim} (with \texttt{symmetric\_finrank} in \texttt{ToricPath\_SymDim} and the counting lemmas in \texttt{ToricPath\_GapCount}), and \texttt{pattern\_family\_nonconstant} is in \texttt{ToricPath\_Index}. The module \texttt{ToricPath} imports the files for the theorems listed next. The main theorems are the following.
\begin{itemize}
\item \texttt{before\_toric}: the key lemma. \texttt{toric\_example} checks Defant's example $T(45123)=34521$.
\item \texttt{pair\_combination\_homomesic\_iff}: the equivalence in the pair classification. \texttt{before\_antipode\_homomesic} and \texttt{noninversion\_sum\_homomesic}: the first two consequences stated after it, the second with the explicit average $n(n-1)(n-2)/12$.
\item \texttt{pattern\_translate\_homomesic}: Theorem~\ref{thm:index}. \texttt{pattern\_family\_homomesic}: Corollary~\ref{cor:pair}. \texttt{pattern\_family\_nonconstant}: if $k\le n$, $2\le i<j\le k$, $2\le i'<j'\le k$, $i\ne i'$, and $j-i=j'-i'$, then $P_{ij}-P_{i'j'}$ takes a nonzero value at some $\sigma\in S_n$; together with the average $0$ in Corollary~\ref{cor:pair} this shows that it is not constant on $S_n$.
\item \texttt{pattern\_pair\_finrank}: Theorem~\ref{thm:dim}. \texttt{symmetric\_finrank}: the dimension count for the polynomials $g_e$ in its proof.
\end{itemize}
The file \texttt{ToricPath\_Period} proves \texttt{minimalPeriod\_toric}: for $n\ge3$ every $T$-orbit on $S_n$ has length exactly $n-1$, the path case of \cite[Theorem~1.3]{defant}. The other theorems do not use it.

{\raggedright The files \texttt{Check/ToricPath}, \texttt{Check/ToricPathPairs}, and \texttt{Check/ToricPathPatterns} restate these theorems and print their axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} occur. The proofs use neither \texttt{sorry} nor \texttt{native\_decide}. The dimension of the coefficient space in the pair classification, the statement about the $i$th letter of $D(\sigma)$, and the computations of Section~\ref{sec:finite} are not formalized. The source ($14$ files, $7{,}533$ lines) is available at \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{6acfeca678c1c3150efd8969cea2c5f49460d1e1}).\par}

\paragraph{Versions.} Version~1 is \href{https://doi.org/10.5281/zenodo.25531592}{doi:10.5281/zenodo.25531592}. Version~2 spells out the induction in the proof of the key lemma, adds the formalization of the orbit length, and clarifies some notation. The results are unchanged.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed. A draft of Version~2 was reviewed with the assistance of Gemini (Google), and Version~2 incorporates the resulting corrections.

\end{document}